\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage{amsmath,amssymb,mathtools,enumitem,needspace,lmodern,microtype,xcolor}
\usepackage[a4paper,hmargin=25mm,top=28mm,bottom=27mm,headheight=13pt,headsep=11pt]{geometry}
\definecolor{refblue}{rgb}{0,0,1}
\definecolor{citered}{rgb}{1,0,0}
\usepackage[unicode,colorlinks,linkcolor=refblue,citecolor=citered,urlcolor=refblue,
 linktoc=section,bookmarksnumbered]{hyperref}
\hypersetup{pdfauthor={},pdftitle={The equivalence of the three-variable Abhyankar-Sathaye conjecture, Gupta's Question 4B and the plane extension problem}}
\allowdisplaybreaks[2]
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.35em,itemsep=2pt,parsep=0pt,topsep=4pt}
\numberwithin{equation}{section}
\newtheorem{main}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\Ga}{\mathbb G_a}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\AS}{\mathrm{AS}_3}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Jac}{Jac}
\DeclareMathOperator{\Span}{span}
\title[The Abhyankar--Sathaye conjecture and the extension problem]{The equivalence of the three-variable Abhyankar--Sathaye conjecture, Gupta's Question 4B and the plane extension problem}
\date{December 31, 2026}
\subjclass[2020]{Primary 14R10, 14R20. Secondary 14J50, 16S32, 57K10}
\keywords{Abhyankar--Sathaye conjecture, affine plane, extension of automorphisms, locally nilpotent derivation, Weyl algebra}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{tangqy24@mails.tsinghua.edu.cn}}
\begin{document}
\begin{abstract}
We prove that, over any field of characteristic zero, the three-variable Abhyankar--Sathaye conjecture is equivalent to an affirmative answer to Gupta's Question 4B and to the extension of automorphisms of closed affine planes in affine three-space. We characterize coordinates among equations of such planes by the extension of one quadratic H\'enon map and by translation in the third Weyl algebra. We answer Gupta's Question 4A (2022) affirmatively.
\end{abstract}
\maketitle
\markboth{Affine planes in three-space}{The Abhyankar--Sathaye conjecture and the extension problem}
\tableofcontents

\section{Introduction}\label{intro}
Let $k$ be a field of characteristic zero and $\bar k$ an algebraic closure. Write $k^{[n]}$ for a polynomial algebra in $n$ variables over $k$ and $\A^n_k$ for affine $n$-space. An element of a polynomial algebra is a \emph{coordinate} if it occurs in a set of polynomial generators of cardinality equal to the dimension. Put
\begin{equation}\label{plane}
 A=k[X,Y,T],\qquad S=\Spec(A/(f)),\qquad A/(f)\simeq_k k^{[2]} .
\end{equation}
The assertion $\AS(k)$ says that every $f$ satisfying \eqref{plane} is a coordinate of $A$. Geometrically this means that an ambient automorphism takes $S$ onto a coordinate plane. Indeed, a generator of the ideal of such a plane pulls back to a nonzero constant multiple of $f$. Conversely every closed embedding of $\A^2_k$ in $\A^3_k$ arises in \eqref{plane}, since a height-one prime of $A$ is principal.

\subsection{The epimorphism problem}
In two variables the corresponding assertion is the epimorphism theorem of Abhyankar and Moh \cite{AM} and Suzuki \cite{Suz}. In particular, a closed affine line in the complex plane is a coordinate line in suitable polynomial coordinates. We use this result for a curve in a quotient and for a curve obtained by projection. Russell and Sathaye \cite{Forty} give a historical account of the theorem.

In 1976 Sathaye \cite[p.~1]{Sa} asked three questions starting with a single fiber isomorphic to affine space. In dimension three, his Q(1.3) asks whether every fiber over $\bar k$ is an affine plane, and Q(2.3) asks whether the generic fiber over $k(t)$ is an affine plane. His Q(3.3) asks whether the defining polynomial is a coordinate. The latter is precisely $\AS(k)$. A coordinate gives a product projection and hence answers the first two questions for that polynomial as well.

One approach fixes a variable $T$ and writes
\begin{equation}\label{expansion}
 f=\sum_{i=0}^m a_i(X,Y)T^i,\qquad a_m\ne0 .
\end{equation}
Sathaye \cite{Sa} proved rectifiability for $m=1$ in characteristic zero. Russell \cite{Ru} treated linear planes over arbitrary fields. Wright \cite{Wr} studied $aT^m-b$ over an algebraically closed field when the characteristic does not divide $m$. Russell and Sathaye \cite[Theorem~3.6]{RS} proved in characteristic zero that if $a_1,\ldots,a_m$ have a common nonconstant divisor, then $f$ is a coordinate and $a_m$ is a polynomial in a plane coordinate.

A different restriction is on the total degree. Over an algebraically closed field Blanc and van Santen \cite[Corollary~2.2.3]{BS} treated degrees at most three. Kurz \cite[Theorem~A]{Kurz} gives a classification in degree four. The four-variable situation is different. The example in \cite{Four} has zero fiber isomorphic to affine three-space and is a noncoordinate. The example in \cite{StableFour} even becomes a coordinate upon adjoining one variable. For the three-variable criterion of Theorem~\ref{D}, cancellation is used only for surfaces.

In her 2022 ICM article Gupta \cite[\S5, pp.~1587--1588]{Gu} separated two questions about \eqref{expansion}.\par\smallskip
\noindent\textbf{4A.}\enspace Is there a coordinate $c$ of $k[X,Y]$ with $a_m\in k[c]$?
\par\noindent\textbf{4B.}\enspace If $a_m\in k[X]$, is $f$ a coordinate of $A$?
\par\smallskip
For $m=2$, Gupta records the affirmative answer to 4A in the thesis of Sangines Garcia \cite{Gar} and a second proof by Bhatwadekar and Gupta. The projection is fixed in 4A. In particular, replacing $T$ by a new direction in three-space changes the question.

\subsection{The extension problem}
For a closed subvariety of affine space one can ask which of its automorphisms extend to the ambient space. Kraft \cite[\S4, Remark~3, p.~304]{Kraft} discusses this question alongside the problem of pointwise stabilizers, referring to work of Jelonek \cite{Je1,Je2}. For extension to a prescribed embedding and for simultaneous extension see also Blanc, Furter and Poloni \cite{BFP}. For a hypersurface as in \eqref{plane}, extending an isomorphism onto a coordinate plane already gives rectifiability. The extension problem for automorphisms keeps the image $S$ fixed. It asks for an ambient automorphism for each prescribed automorphism of $S$ separately. The restriction map may therefore be studied without choosing a group section.

\begin{main}\label{A}
For each field $k$ of characteristic zero the following assertions are equivalent.
\begin{enumerate}
\item $\AS(k)$ holds.
\item Gupta's Question 4B has an affirmative answer over $k$.
\item For a fixed integer $N\ge2$, every $f$ satisfying \eqref{plane} and having leading $T$-term $X^dT^{Nd}$ for some $d\ge1$ is a coordinate.
\item For every closed embedding $\A^2_k\hookrightarrow\A^3_k$, every $k$-automorphism of its image extends to a $k$-automorphism of $\A^3_k$.
\end{enumerate}
One may choose any $N\ge2$ in \textup{(iii)}.
\end{main}

The equivalence with 4B alone follows by taking a direction on which the highest homogeneous part of $f$ is nonzero. The leading coefficient is then constant. Part \textup{(iii)} gives a reduction with a prescribed nonconstant leading coefficient. The next result keeps the projection fixed.

\begin{main}[Gupta's Question 4A]\label{B}
Under \eqref{plane} and \eqref{expansion} there are $c,d\in k[X,Y]$ such that
\[
 k[X,Y]=k[c,d],\qquad a_m\in k[c].
\]
If $m>0$ and $a_m\in k[X]$, then for each multiple root $\alpha$ of $a_m$ in $\bar k$, the polynomial $a_{m-1}(\alpha,Y)$ belongs to $\bar k+\bar kY$.
\end{main}

Thus for each $m>0$ the degree-$m$ case of 4B is equivalent to rectifiability of all the planes \eqref{plane} of $T$-degree $m$. Indeed a change from $(X,Y)$ to $(c,d)$ preserves that degree.

Choose any isomorphism $S\simeq\A^2_k$ and denote its coordinates by $(r,s)$. Write
\[
 G_S=\{g\in\Aut_k(\A^3_k)\mid g(S)=S\}.
\]
All actions and automorphisms are algebraic. An extension of an automorphism of $S$ means an element of $G_S$ with that restriction. A derivation $D$ is \emph{locally nilpotent} if for each $b$ some positive power of $D$ kills $b$.

\begin{main}\label{C}
For a fixed $f$ as in \eqref{plane} and a fixed choice of $(r,s)$ the following are equivalent.
\begin{enumerate}
\item $f$ is a coordinate of $A$.
\item The restriction $G_S\to\Aut_k(S)$ is surjective.
\item The automorphism $J(r,s)=(s,s^2-r)$ extends to a $k$-automorphism of $\A^3_k$.
\item There exists a nonzero locally nilpotent $k$-derivation $D$ of $A$ with $D(f)=0$.
\item The complement $\A^3_k\setminus S$ admits a nontrivial action of the additive group $\Ga$ over $k$.
\end{enumerate}
If $k$ is uncountable, these are further equivalent to each of the following.
\begin{enumerate}[start=6]
\item $G_S$ is uncountable.
\item For uncountably many $b\in k$, the translation $(r,s)\mapsto(r+b,s)$ extends to a $k$-automorphism of $\A^3_k$.
\end{enumerate}
\end{main}

The inverse of $J$ is $(r,s)\mapsto(r^2-s,r)$. An extension $h$ satisfies $h^*f=af$ for some $a\in k^*$. The criterion places no restriction on the normal multiplier $a$.

For the last criterion write $x=(x_1,x_2,x_3)=(X,Y,T)$. The $N$th Weyl algebra $W_N(k)$ has generators $x_i,\partial_i$ for $1\le i\le N$ with relations
\[
 [\partial_i,x_j]=\delta_{ij},\qquad [x_i,x_j]=[\partial_i,\partial_j]=0 ,
 \qquad [P,Q]=PQ-QP .
\]
We regard $f$ as a multiplication operator for $N\ge3$. Write $I_e$ for the identity matrix of size $e$.

\begin{main}\label{D}
Under \eqref{plane} the following conditions are equivalent.
\begin{enumerate}
\item $f$ is a coordinate.
\item Some $\Phi\in\Aut_k(W_3(k))$ satisfies $\Phi(f)=f+1$.
\item For some $N\ge3$ and $e\ge1$ a $k$-algebra automorphism of $\Mat_e(W_N(k))$ takes $fI_e$ to $(f+1)I_e$.
\item Some $P\in W_3(k)$ satisfies $[P,f]=1$ and $\ad P=[P,-]$ is locally nilpotent.
\item For some $l\ge3$ a polynomial automorphism $L$ of $\A^l_k$ satisfies $f\circ L=f+1$, where $f$ uses the first three variables.
\item There exists $B\in k[x_1,x_2,x_3,y_1,y_2,y_3]$ whose gradient $(B_x,B_y)$ is a polynomial automorphism of $\A^6_k$ and satisfies $f(B_y)=f(x)+1$. Here $B_x$ and $B_y$ are the two triples of partial derivatives.
\end{enumerate}
In \textup{(iii)} one can prescribe any $N\ge3$ and $e\ge1$. The automorphisms in \textup{(ii)} and \textup{(iii)} range over all algebra automorphisms over $k$, with no filtration condition.
\end{main}

\subsection{Methods of proof}
The projection in Theorem~\ref{B} gives families of embedded complex disks near the line at infinity of the source plane. A limiting parametrization may cover its image several times. We use the Alexander polynomial of a cable to prove smoothness of the reduced image and local intersection numbers to separate its branches.

For Theorem~\ref{C} we first pass to the complement of $S$. The quotient theorem of Kaliman \cite{K04} confines the exceptional curves of an additive action to finitely many levels of $f$. An uncountable stabilizer supplies an algebraic group action by a Laurent series argument. For one H\'enon map we instead use its degree growth on a line. Reduction to an odd characteristic makes the normal multiplier torsion. We transfer the resulting boundary graph to characteristic zero and use integral monodromy and descent on the generic surface.

For Theorem~\ref{D} we use the positive characteristic center of the Weyl algebra as in Belov-Kanel and Kontsevich \cite{BKK}. Bounds for an automorphism and its inverse give a polynomial translation after adding variables. The iterates provide infinitely many plane fibers.

\section{Limits of embedded disks}\label{limits}

We first prove a local assertion. The multiplicity of the parametrization at the special value will be important. For example, the embeddings $u\mapsto (u^n,hu)$ for $h\ne0$ specialize to an $n$-fold parametrization of a smooth branch.

\begin{lemma}\label{disk}
Let $(X(u,h),Y(u,h))$ be holomorphic in a neighborhood of $(0,0)$ in $\C^2$. Suppose that for all sufficiently small $h\ne0$ the map in $u$ is a holomorphic embedding on a fixed neighborhood of $0$. If the map at $h=0$ is nonconstant, its reduced image branch at the center is smooth.
\end{lemma}

\begin{proof}
Suppose that the branch is singular. Translate the image of the origin to the origin and make a linear change so that the first coordinate has the smaller order and the tangent line is $Y=0$. Write $X(u,0)=u^n$ times a unit. Absorbing an analytic $n$th root of the unit in the parameter gives
\[
 X(u,0)=u^n,\qquad Y(u,0)=\sum_{k>n} b_k u^k.
\]
There is a least $k_1$ with $b_{k_1}\ne0$ and $n\nmid k_1$. Otherwise $Y(u,0)$ would be a convergent power series in $u^n$ and the branch would be a graph.

\smallskip
\noindent\textit{A slice knot.}
Choose $r>0$ small. On a closed annulus about $|z|=r$ the equation $X(U,h)=z^n$ has a solution $U(z,h)$ holomorphic near the annulus for small $h$, with $U(z,0)=z$. Indeed, the derivative in $U$ at $h=0$ is $nz^{n-1}\ne0$, and uniqueness in the implicit function theorem glues the local solutions. Put $\mu_n=\{\xi\in\C\mid \xi^n=1\}$. For $|z|=r$ the $n$ solutions $U(\xi z,h)$, $\xi\in\mu_n$, are distinct. They exhaust the solutions in $|u|\le 2r$ by Rouch\'e's theorem on $|u|=2r$.

For $h$ sufficiently small the set
\[
 D_h=\{u\mid |u|\le2r,\ |X(u,h)|\le r^n\}
\]
is a smooth closed disk. In fact $|X(u,h)|^2-r^{2n}$ has strictly positive radial derivative on $r/2\le |u|\le2r$ and is negative on $|u|\le r/2$ and positive on $|u|=2r$. These strict inequalities persist from $h=0$ by compactness. Fix $h\ne0$ and choose $R$ larger than $\max_{D_h}|Y(u,h)|$. The boundary of the image disk in the bidisk of radii $r^n,R$ is parametrized once by
\begin{equation}\label{boundaryknot}
 |z|=r,\qquad z\longmapsto (z^n,B(z,h)),\qquad B(z,h)=Y(U(z,h),h).
\end{equation}
The disk meets the boundary transversely by the radial derivative calculation. Rounding the corners away from the disk gives a smooth four-ball. Thus \eqref{boundaryknot} is a slice knot, that is, a knot in the three-sphere bounding a smooth properly embedded disk in the four-ball.

\smallskip
\noindent\textit{Separating the sheets.}
Expand $B(z,h)=\sum_{j\ge0}h^j B_j(z)$. Each $B_j$ is a meromorphic germ at $z=0$. Indeed, in $U=z+\sum_{j\ge1}h^j U_j(z)$ the coefficient equation for $U_j$ is linear with coefficient $nz^{n-1}$. Its other terms use only the preceding $U_i$ and derivatives of holomorphic functions at $z$. This proves the assertion by induction and substitution in $Y$. The expansions for fixed $j$ are independent of the annulus by this recursion.

For each $\xi\in\mu_n\setminus\{1\}$ consider
\[
 B(z,h)-B(\xi z,h).
\]
This difference has a first nonzero coefficient in $h$. Otherwise the difference would vanish on the annulus for all small $h$, contradicting injectivity. In this coefficient take the first nonzero Laurent term in $z$. It has the form $b(1-\xi^k)z^k$, where $b z^k$ occurs in $B_j$. Retain the term $bh^jz^k$ of $B$. List the union of these finitely many selected terms as
\[
 B^*(z,h)=\sum_{i=1}^l \beta_i h^{j_i} z^{k_i}
\]
in lexicographic order of $(j_i,k_i)$. The first term has $j_1=0$ and exponent $k_1$ as above. Set $g_0=n$ and $g_i=\gcd(g_{i-1},k_i)$. The roots of unity in $\mu_n$ fixing every one of the first $i$ monomials form $\mu_{g_i}$. Each selected term separates some root fixing all preceding terms. Hence
\[
 n=g_0>g_1>\cdots>g_l=1 .
\]

The replacement of $B$ by $B^*$ in \eqref{boundaryknot} is an isotopy. For a given $\xi$ the full and truncated differences have the same first term
$L_\xi=\beta_i(1-\xi^{k_i})h^{j_i}z^{k_i}$.
First choose $r$ small enough that the rest of the Laurent series of the coefficient of $h^{j_i}$, multiplied by $h^{j_i}$, has modulus less than $|L_\xi|/6$ on $|z|=r$ for both differences. Then choose $|h|>0$ small enough that the higher powers of $h$ contribute less than $|L_\xi|/6$, by uniform convergence on this circle. These choices can be made for all $\xi$ at once. The straight-line interpolation of the two differences stays within $|L_\xi|/3$ of $L_\xi$. Consequently distinct points over the same first coordinate stay distinct. The first coordinate itself gives immersion throughout the interpolation. We may enlarge $R$ to contain the interpolation in the open side $|Y|<R$.

\smallskip
\noindent\textit{The successive cables.}
Let $K_i$ be the image obtained by keeping the first $i$ terms of $B^*$, traversed once, with $K_0$ the circle $(z^n,0)$. The preceding estimates apply to every partial sum for every pair of sheets separated by that sum, by decreasing $r$ and then $|h|$ if necessary. Thus the parameter on $K_i$ is $z^{g_i}$. Moreover, the modulus of the $i$th term can be made less than one third of the minimum distance between distinct points of $K_{i-1}$ over any common first coordinate whenever there are such points. Indeed that distance is bounded below by two thirds of the modulus of a first separating difference of earlier index. The ratio of the new term to that difference tends to zero with $r$ if the $h$-orders agree, and with $h$ for fixed $r$ otherwise. Only finitely many estimates are required.

Choose $R$ large enough to accommodate all the following tubes before rounding the corners. Vertical disks in the second coordinate give a tube about $K_{i-1}$ since the first projection is a covering of a circle. The estimate makes the disks of radius $|\beta_i h^{j_i}|r^{k_i}$ disjoint over each first coordinate. On their boundary the longitudinal winding of $K_i$ is $p_i=g_{i-1}/g_i$ and its meridional winding in this framing is $k_i/g_i$. Indeed the parameter $z^{g_i}$ enters the preceding core as $(z^{g_i})^{p_i}$ and the displacement as $\beta_i h^{j_i}(z^{g_i})^{k_i/g_i}$. In the zero-linking framing the meridional winding becomes
\[
 q_i=k_i/g_i+e_i p_i,\qquad e_i\in\Z,
\]
because two longitudes differ by an integral multiple of the meridian. Hence $\gcd(p_i,q_i)=1$ and $p_i>1$, so $q_i\ne0$. In other words $K_i$ is the $(p_i,q_i)$-cable of $K_{i-1}$. The core $K_0$ and a small constant vertical push-off bound disjoint parallel disks in the bidisk, giving linking number zero. Thus $K_1$ is the torus knot $T(n/g_1,k_1/g_1)$ with both entries greater than one.

\smallskip
\noindent\textit{The Alexander polynomial.}
Let $\Delta_K$ be the Alexander polynomial of a knot $K$. Write $\doteq$ for equality up to a unit in $\Z[t,t^{-1}]$. For a cable $K_{p,q}$ of longitudinal winding $p>1$ the classical formulas are \cite[p.~2]{cables}
\[
 \Delta_{K_{p,q}}(t)\doteq\Delta_K(t^p)\Delta_{T(p,q)}(t),\qquad
 \Delta_{T(p,q)}(t)\doteq
 \frac{(t^{p|q|}-1)(t-1)}{(t^p-1)(t^{|q|}-1)}.
\]
The absolute value accounts for the mirror torus knot when $q<0$. For $K_1$ a primitive $(p_1q_1)$th root of unity is a simple root. Suppose now that $\alpha\ne1$ is a unit-circle root of odd multiplicity for $\Delta_K$. Choose $\beta$ with $\beta^p=\alpha$. If $\alpha^{|q|}\ne1$, the torus factor is nonzero at every such $\beta$. If $\alpha^{|q|}=1$, choose $\beta\in\mu_{|q|}$ using coprimality. At this $\beta$ the factors $t^{p|q|}-1$ and $t^{|q|}-1$ both have simple zeros, while $\beta-1$ and $\beta^p-1$ are nonzero. Again the torus factor is nonzero. The map $t\mapsto t^p$ has nonzero derivative at $\beta$, so its substitution preserves the multiplicity. Induction gives a unit-circle root of odd multiplicity for $\Delta_{K_l}$.

By Fox and Milnor \cite[Theorem~2]{FM} a slice knot has Alexander polynomial $A(t)A(t^{-1})$ up to units, with $A$ an integral polynomial. At a point of the unit circle, inversion agrees with conjugation. The two factors therefore have the same multiplicity there. This contradicts sliceness of $K_l$ and proves the lemma.
\end{proof}

\Needspace{10\baselineskip}
\section{Projection of an embedded plane}\label{projection}

\begin{lemma}\label{curve}
A smooth integral affine curve over $\C$ admitting a nonconstant morphism from $\A^1_\C$ is isomorphic to $\A^1_\C$.
\end{lemma}
\begin{proof}
The map extends to a nonconstant morphism from $\PP^1$ to the smooth projective completion of the curve, by properness and smoothness of the source. It is surjective, and the Riemann--Hurwitz formula gives genus zero for the target. Each point omitted by the affine curve must have a preimage at infinity. There is at most one such point and there is at least one, since a complete integral affine variety has dimension zero.
\end{proof}

To treat the two leading coefficients together we allow the coordinates of the projection plane to vary with a parameter $\lambda$.

\begin{theorem}\label{moving}
Assume \eqref{plane} and \eqref{expansion} with $m>0$. Let $N$ be a positive integer and let $\Phi_\lambda=(P,Q)$ be an automorphism of the plane over $k[\lambda,\lambda^{-1}]$, with $P,Q\in k[\lambda,U,V]$. Choose the integer $j$ for which
\begin{equation}\label{move}
 G(\lambda,U,V)=\lambda^j f(P,Q,\lambda^{-N})\in k[\lambda,U,V],
 \qquad H(U,V)=G(0,U,V)\ne0.
\end{equation}
Then $H\in k[c]$ for a coordinate $c$ of $k[U,V]$.
\end{theorem}

The Laurent polynomial $f(P,Q,\lambda^{-N})$ is nonzero since $T\mapsto\lambda^{-N}$ gives an injection on the coefficient ring $k[T]$ and $\Phi_\lambda$ is invertible after inverting $\lambda$. Thus $j$ is the negative of its least exponent of $\lambda$.

\begin{proof}
We first take $k=\C$ and $H$ nonconstant. Within this proof write $x,y,t$ for the restrictions of $X,Y,T$ to $S$ and $K=\C(S)$ for its function field. If $t$ were constant, say $\tau$, the prime generator $f$ would divide $T-\tau$, and \eqref{move} would give constant $H$. Also, at least one of $x,y$ is nonconstant, since $x,y,t$ generate a ring of dimension two.

\smallskip
\noindent\textit{A valuation over a component.}
Let $D$ be an irreducible component of the reduced curve $V(H)_{\mathrm{red}}$. Choose a reduced irreducible component of $V(G)$ containing $\{0\}\times D$. It is a surface meeting $\lambda\ne0$, since $\lambda\nmid G$. Its normalization is finite and has a prime divisor dominating $\{0\}\times D$ by lying over and preservation of dimension under finite morphisms. The associated valuation $\nu'$ has
\[
 \nu'(\lambda)>0,\qquad \nu'(U),\nu'(V)\ge0.
\]
The residues of $U,V$ define the generic point of $D$.

Over $\lambda\ne0$ the equations $x=P$, $y=Q$, $t=\lambda^{-N}$ identify $V(G)$ with the cover of $S_{t\ne0}$ obtained by adjoining $\lambda$ with $\lambda^N=t^{-1}$. The cover is finite \'etale, as the derivative $N\lambda^{N-1}$ is a unit. Each component dominates the base, since it is open and closed in the smooth cover and its image is open and closed in the integral base. The chosen component therefore has function field $K(\lambda)$ for one choice of root. In particular
\[
 \nu'(x),\nu'(y)\ge0,\qquad \nu'(t)=-N\nu'(\lambda)<0.
\]

The restriction $\nu$ of $\nu'$ to $K$, normalized to have value group $\Z$, has residue field of transcendence degree one over $\C$. Indeed the residue extension of a finite extension of valued fields is finite. Identify $S$ with the source affine plane of the embedding and complete this plane to $\PP^2$. To realize $\nu$ by a divisor choose a rational function of value zero with transcendental residue and resolve its map to $\PP^1$ by point blowups \cite[Tag 0C5H]{Stacks}. The center of the valuation on the resolved surface maps to the generic point of $\PP^1$ by the choice of residue. It cannot be the generic point of the surface since $\nu(t)<0$. It is therefore the generic point of a divisor and the local discrete valuation ring there gives $\nu$. Retain only the successive blowups at centers of $\nu$, since other blowups leave a neighborhood of the center unchanged. All centers lie over the line at infinity because $t$ is regular on $S$. The valuation is distinct from that of the original line at infinity, where every nonconstant polynomial on the source plane has a pole, whereas $\nu(x),\nu(y)\ge0$.

\smallskip
\noindent\textit{Local parameters at infinity.}
In this sequence let $P_0$ be the last point blown up at which the reduced boundary has just one component. Such a point exists since the initial boundary is a line. Choose local parameters $w,z$ at $P_0$ with $w=0$ the boundary. Use $z=0$ as an auxiliary axis. The blowup at $P_0$ inserts an exceptional curve of weights $(1,1)$ between the axes of weights $(1,0)$ and $(0,1)$. Each later center is a boundary node. In the two charts of a blowup at a node the substitutions are $(v_1,v_2)=(v_1',v_1'v_2')$ and $(v_1,v_2)=(v_1'v_2',v_2')$. Thus $w,z$ remain monomials, and each new weight vector is the sum of the two adjacent ones. Adjacent pairs have determinant of absolute value one. The final divisor has relatively prime positive weights $(a,b)$.

Its valuation is computed by order in $\rho$ under
\begin{equation}\label{weights}
 w=\rho^a,\qquad z=\rho^b u .
\end{equation}
Indeed in a chart along the final divisor with adjacent weights $(a',b')$, a monomial $w^i z^l$ has order $ai+bl$ and exponent $a'i+b'l$ in the other chart coordinate. Among monomials of equal order the latter exponents are distinct by the determinant condition. There is no cancellation of the lowest order at the generic point. In \eqref{weights} the same terms have distinct powers $u^l$, giving the same order.

Near $P_0$ each of $x,y,t$ has poles only along $w=0$. Multiplication by a sufficient power of $w$ thus gives a holomorphic function. In its Taylor series each weight involves only finitely many monomials. After substitution and division by that power of $w$ we obtain
\begin{equation}\label{inftyexp}
 x=x_0(u)+O(\rho),\qquad y=y_0(u)+O(\rho),\qquad
 t=\rho^{-d}\big(C(u)+O(\rho)\big),
\end{equation}
where $d=-\nu(t)>0$ and $C(u)\ne0$. The coefficients of all powers of $\rho$ are polynomials in $u$. On any fixed bounded closed disk in $u$ the series converge for sufficiently small $|\rho|$, since \eqref{weights} then lies in a smaller polydisk of convergence of the Taylor series.

In fact $C$ is constant. If it had a zero, take a small circle enclosing it on which $C$ has no zero. By Rouch\'e's theorem $\rho^d t$ has a zero inside that circle for every sufficiently small $\rho\ne0$. Along a sequence of these points with $\rho\to0$, the values of $x,y$ are bounded by \eqref{inftyexp}, and $t=0$. The two affine coordinates on the source plane are polynomials in $x,y,t$, hence bounded. But $w,z\to0$, so the images in the original $\PP^2$ tend to the image of $P_0$ on the line at infinity. This is impossible.

\smallskip
\noindent\textit{Embedded disks at fixed height.}
Off $\rho=0$ the coincidences of \eqref{weights} are precisely the orbits of
\[
 (\rho,u)\longmapsto(\xi\rho,\xi^{-b}u),\qquad \xi\in\mu_a .
\]
Since $t$ is invariant and $C$ is a nonzero constant, comparison of the terms of order $-d$ gives $a\mid d$. On a fixed closed $u$-disk centered at zero and for $|\rho|$ small, $\rho^d t$ stays in a small disk about $C$ disjoint from zero. Choose one analytic branch and put
\[
 h=\rho(\rho^d t)^{-1/d}.
\]
The factor multiplying $\rho$ is invariant under $\mu_a$, so $(h,u)$ transforms as $(\xi h,\xi^{-b}u)$. The derivative of $h$ in $\rho$ at $\rho=0$ is a nonzero constant independent of $u$. The analytic inverse function theorem and compactness give a holomorphic inverse $\rho=\rho(h,u)$ for $|h|$ small on a neighborhood of the chosen disk. The local inverses agree by uniqueness near $\rho=0$. The binomial expansion of the root and the recursive reversion of the series divide only by nonzero constants. Thus
\[
 t=h^{-d},\qquad x,y\in\C[u][[h]]
\]
with convergent expansions on each such disk.

For fixed small $h\ne0$ the map $u\mapsto(x,y)$ is injective. Equality of these two values gives equality of the triples $(x,y,t)$, hence of source points and of $(w,z)$, since all blowups are isomorphisms over the affine plane. The only element of $\mu_a$ fixing $h$ is $1$. The Jacobian of \eqref{weights} is $a\rho^{a+b-1}\ne0$ there, so $h,u$ are local coordinates on the source, and $\partial t/\partial h=-d h^{-d-1}\ne0$. Consequently the level of $t$ is smooth there and $u$ is its local coordinate. The closed embedding of $S$ identifies this level with the plane curve at that height. The disks are therefore embedded and open in its smooth locus.

\smallskip
\noindent\textit{Return to the moving coordinates.}
The substitution above embeds $K$ in $\C(u)((h))$ with order valuation $\nu$. Set $h=\epsilon^N$. Since $Z^N-t^{-1}=Z^N-\epsilon^{Nd}$ splits over $\C(u)((\epsilon))$, the embedding extends to $K(\lambda)$ with
\[
 \lambda=\zeta\epsilon^d,\qquad \zeta^N=1.
\]
We may choose the extension so that the $\epsilon$-order induces $\nu'$ up to a positive factor. Indeed $K(\lambda)/K$ is Galois since it contains all the roots $\xi\lambda$, $\xi\in\mu_N$. The Galois group acts transitively on the extensions of $\nu$ \cite[Tag 09EA]{Stacks}, so precomposing any extension of the embedding by a suitable group element suffices.

Now $(U,V)=\Phi_\lambda^{-1}(x,y)$ has convergent Laurent expansions in $\epsilon$ with polynomial coefficients in $u$ and a finite principal part. Since $\nu'(U),\nu'(V)\ge0$, all coefficients of negative powers vanish in $\C(u)$ and hence vanish identically as polynomials. We obtain a holomorphic family on each fixed bounded disk whose central pair $(U_0(u),V_0(u))$ consists of polynomials. The residue computation gives a dominant map $\A^1_\C\to D$ by this pair. For $\epsilon\ne0$ the plane automorphism preserves the embedding of the disks and their openness in the smooth locus of the curve $G(\lambda,U,V)=0$.

Write $R_D=\C[D]$ and let $\widetilde R_D$ denote its integral closure in its fraction field. The map just constructed gives
\[
 R_D\ \subset\ \widetilde R_D\ \subset\ \C[u] .
\]
The second inclusion follows from integral closedness of $\C[u]$. A nonconstant polynomial $p(u)$ among $U_0,V_0$ makes $u$ integral over $\C[p(u)]$, by dividing $p(Z)-p(u)$ by its leading coefficient. Hence $\C[u]$ is finite over both intermediate rings. By lying over, every point of the normalization of $D$ has a preimage on the parameter line. Points of the normalization over a point of $D$ correspond to its local analytic branches. A finite map between smooth complex curves has local form $z\mapsto z^e$ in suitable parameters, by absorbing the unit of its leading term into the source parameter. Hence every local analytic branch at a finite point is parametrized by a central disk, possibly with a multiple covering. Having chosen its center, we can enlarge the original $u$-disk and decrease the bound on $|\epsilon|$.

\smallskip
\noindent\textit{Separation of branches.}
By Lemma~\ref{disk}, translated to the chosen centers, each reduced branch is smooth. Suppose two distinct branches meet. Let $F_i(u_i,\epsilon_i)$ be their disk maps, with $u_i=0$ over the intersection and $\lambda=\zeta_i\epsilon_i^{d_i}$ for $i=1,2$. This also allows two branches on the same irreducible component. The map
\[
 (u_1,u_2)\longmapsto F_1(u_1,0)-F_2(u_2,0)
\]
has an isolated zero at the origin since the branches meet only there locally and the two parametrizations have discrete fibers. Its local degree is positive. Indeed the local degree of a holomorphic map at an isolated zero is the length of its local algebra, equivalently the number of inverse images of a nearby regular value counted with complex orientation.

For a common multiple $M$ of $d_1,d_2$ set $\lambda=\eta^M$ and $\epsilon_i=\xi_i\eta^{M/d_i}$ with $\xi_i^{d_i}=\zeta_i^{-1}$. Take a small closed product of disks containing only the central zero in its interior and no zero on its boundary. For small $\eta$ the perturbed difference stays nonzero on the boundary by compactness. Invariance of degree gives a zero inside. The zero set is compact and analytic in the open product, hence finite by the maximum principle on compact analytic sets. For $\eta\ne0$ the two disks at any coincidence are open in the smooth locus of the same plane curve at the same value of $\lambda$. Their local inverses identify the coincidence set there with an open curve germ, contradicting finiteness.

Thus the reduced curve is a disjoint union of smooth components, each isomorphic to $\A^1_\C$ by Lemma~\ref{curve}. The Abhyankar--Moh--Suzuki theorem \cite{AM,Suz} gives a coordinate $c$ of $\C[U,V]$ making one component $c=0$. On any other component $c$ is a nowhere vanishing polynomial on an affine line, hence constant. Such a component equals the entire fiber of $c$ containing it, since that fiber is an irreducible curve. Unique factorization now yields
\[
 H=\gamma\prod_i(c-\alpha_i)^{m_i},\qquad
 \gamma\in\C^*,\quad \alpha_i\in\C,\quad m_i\ge1 .
\]

\smallskip
\noindent\textit{Descent.}
For constant $H$ take $c=U$. Otherwise choose a subfield $k_0\subset k$ finitely generated over $\Q$ containing all coefficients of $f$, $\Phi_\lambda$ and its inverse, and polynomial representatives of the quotient isomorphism in \eqref{plane} and its inverse. Include also the coefficients expressing the composite identities modulo $f$ as multiples of $f$. Embed $k_0$ in $\C$. The result over $\C$ supplies coordinates $c,d$, the inverse change and a polynomial $B$ such that $H=B(c)$. With these degrees bounded by the degrees of the witnesses, both inverse identities and $H=B(c)$ form finitely many polynomial equations over $k_0$. Their ideal is proper even over an algebraic closure of $k_0$ inside $\C$. By the Nullstellensatz there are witnesses over a finite extension, which we enlarge to a finite Galois extension $L/k_0$.

In $L[U,V]=L[c,d]$ the integral closure of $L[H]$ relative to this ring is $L[c]$. Indeed $c$ is integral by $H=B(c)$, whereas any element of positive $d$-degree is transcendental over $L(c)$. Hence for $\sigma\in\Gal(L/k_0)$ we have $L[\sigma c]=L[c]$. Comparing degrees of the inverse univariate substitutions gives $\sigma c=a_\sigma c+b_\sigma$, with $a_\sigma\in L^*$ and $b_\sigma\in L$. Subtract the constant term of $c$ and scale one nonconstant coefficient to $1$. In this normalization comparison of these two coefficients gives $b_\sigma=0$ and $a_\sigma=1$. Thus $c$ is defined over $k_0$.

The Jacobian determinant $\Jac(c,d)$ is a nonzero constant by the inverse identities. Scale $d$ to obtain $\Jac(c,d)=1$. Since $\sigma c=c$ and $L[c,\sigma d]=L[c,d]$, comparing degrees in $d$ in the two inverse substitutions gives $\sigma d=\lambda_\sigma d+P_\sigma(c)$ with $\lambda_\sigma\in L[c]^*=L^*$. The Jacobian equality forces $\lambda_\sigma=1$. Averaging the conjugates of $d$ gives a polynomial over $k_0$ differing from $d$ by a polynomial in $c$, hence a coordinate companion. Both the inverse of this new coordinate pair and the expression for $H$ in $c$ have coefficients in $k_0$ by uniqueness and Galois invariance. Extension of scalars to $k$ proves the theorem.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{B}]
For $m>0$ take $P=U$, $Q=V$, $N=1$ in Theorem~\ref{moving}. Then $j=m$ and $H=a_m(U,V)$, giving the answer to \cite[Question~4A]{Gu}. For $m=0$ over $\C$, the curve $V(f)\subset\A^2_\C$ is smooth and integral since its product with the affine line is the plane. Take two points in the source plane projecting to different points of the curve. The line joining them dominates the curve. Lemma~\ref{curve} and \cite{AM,Suz} show that $f$ is a plane coordinate up to a scalar. The same descent argument with $H=f$ gives the desired conclusion over $k$.

Suppose $m>0$ and $a_m\in k[X]$. At a root $\alpha$ of multiplicity $p>1$ write $a_m(X)=(X-\alpha)^p b(X)$ with $b(\alpha)\ne0$. Over $\bar k$ put $P=\alpha+\lambda U$, $Q=V$ and $N=p$. The inverse is $((X-\alpha)/\lambda,Y)$. Multiplication by $\lambda^{p(m-1)}$ gives
\[
 U^p b(\alpha+\lambda U)+a_{m-1}(\alpha+\lambda U,V)
 +\sum_{i=0}^{m-2}\lambda^{p(m-1-i)}a_i(\alpha+\lambda U,V).
\]
The value at $\lambda=0$ is $H=b(\alpha)U^p+a_{m-1}(\alpha,V)\ne0$. If the second term had degree at least two in $V$, the critical locus of $H$ would be the nonempty finite set defined by $U=0$ and $\partial_V a_{m-1}(\alpha,V)=0$. Yet Theorem~\ref{moving} gives $H=B(c)$ for a coordinate $c$. Since $dc$ is nowhere zero, this critical locus is a union of whole fibers of $c$, a contradiction.
\end{proof}

\begin{example}
The regularity of the forward substitution at $\lambda=0$ in Theorem~\ref{moving} is essential. Take $f=T+XY$. It is a coordinate since $T=f-XY$. For $P=\lambda^{-1}U$, $Q=V$ and $N=1$ we get
\[
 \lambda f(P,Q,\lambda^{-1})=1+UV .
\]
The zero curve has coordinate ring $k[U,U^{-1}]$ via $V=-U^{-1}$ and is geometrically integral. If $1+UV=B(c)$ for a plane coordinate $c$, factorization over $\bar k$ would make $B$ linear and the zero curve an affine line. Its nonconstant unit $U$ rules this out.
\end{example}
\section{Additive actions and the stabilizer}\label{actions}
We recall two results on variables over a field $k$ of characteristic zero.
\begin{prop}[Daigle--Kaliman {\cite[Theorem~4.2 and Corollary~4.10]{DKal}}]\label{fibers}
Let $g\in k^{[3]}$ be nonconstant.
If $k^{[3]}/(g-b)\simeq_k k^{[2]}$ for infinitely many $b\in k$, then $g$ is a coordinate. Moreover, if $g$ becomes a coordinate over an extension field of $k$, it is a coordinate over $k$.
\end{prop}
In the first assertion the specified closed points are dense in $\Spec k[g]$. For general complex plane fibers the corresponding theorem is due to Kaliman \cite{K02}.

\subsection{The quotient on the complement}
An action of $\Ga$ on an affine variety in characteristic zero corresponds to a locally nilpotent derivation on its coordinate ring. Indeed, if the coaction has the form $b\mapsto\sum_{i\ge0}D_i(b)z^i$, the group law and multiplication give
\[
 D_0=\mathrm{id},\qquad D_iD_j=\binom{i+j}{i}D_{i+j},
 \qquad D_1(bc)=bD_1(c)+cD_1(b).
\]
Consequently $D_i=D_1^i/i!$, and finiteness on each element gives local nilpotence. Conversely these formulas give the coaction $\exp(zD)$ for any locally nilpotent derivation $D$. A unit maps to a unit in the polynomial ring over a domain and hence is killed by $D$.

\begin{lemma}\label{ga}
Let $k=\C$. If a nonzero locally nilpotent $\C$-derivation $D$ of $\C[X,Y,T]$ kills $f$ in \eqref{plane}, then $f$ is a coordinate.
\end{lemma}
\begin{proof}
By Miyanishi's invariant ring theorem \cite{Miy}, also stated in \cite[Proposition~1.4]{DKal}, $B=\ker D=\C[v,w]$ for some $v,w$. Let $q\colon\A^3\to\Spec B$ be the quotient morphism. For $fb\in B$ we have $0=D(fb)=fD(b)$, so $fA\cap B=fB$. Hence $C=V_{\Spec B}(f)$ is integral and $S\to C$ is dominant. We recall the curve argument of Gurjar, Masuda and Miyanishi \cite[Lemma~2.1.2]{GMM}. Join two points of the parameter plane of $S$ having different images by a line. Its map to $C$ is finite and onto. In fact the image of $\C[C]\hookrightarrow\C[u]$ contains a nonconstant polynomial $P(u)$, and $u$ is integral over $\C[P(u)]$ by the monic equation obtained from $P(Z)-P(u)$. Every point of $C$ therefore has a lift. If a point of $C$ were singular, both partial derivatives of $f$ in $v,w$ would vanish there. The chain rule would give $df=0$ at a lift, contrary to the smoothness of $S$. Lemma~\ref{curve} and the plane epimorphism theorem now give $C\simeq\A^1$ and $B=\C[f,h_0]$.

Put $X^\circ=\A^3\setminus S$. This smooth affine threefold is factorial, since its ring is $A_f$. The pair $(\C^3,X^\circ)$ and the Thom isomorphism for the oriented real normal bundle of rank two give
\begin{equation}\label{thom}
 H_i(X^\circ,\Z)\simeq H_{i+1}(\C^3,X^\circ,\Z)\simeq H_{i-1}(S,\Z)=0
 \quad (i=2,3).
\end{equation}
The cohomological sequence likewise gives $H^3(X^\circ,\Z)=0$. Here $S$ is contractible. The derivation extends to $A_f$ with kernel $B_f$, by $D(b/f^n)=D(b)/f^n$. Its quotient is
\[
 q^\circ\colon X^\circ\longrightarrow \Spec B_f=\Gm\times\A^1 .
\]
Kaliman's theorem \cite[Lemma~2.2, Proposition~3.2(ii) and Theorem~5.2(i)]{K04} for a nontrivial additive action on a smooth factorial affine threefold with the vanishings \eqref{thom} gives a curve $\Gamma$ in this quotient, possibly empty. Off $\Gamma$ the quotient morphism is a product with $\A^1$, and each component of $\Gamma$ is a polynomial curve. For the latter assertion we need only a dominant morphism from $\A^1$ to the component.

The restriction of $f$ to each component pulls back to a unit of $\C[u]$, hence is constant. Thus for all but finitely many $\lambda\in\C^*$ the whole line $f=\lambda$ in $\Spec B_f$ misses $\Gamma$. Its inverse image is $\A^1\times\A^1$ and equals the whole fiber of $f$ at $\lambda$ in $\A^3$. Proposition~\ref{fibers} applies.
\end{proof}

Theorem~2.2.1(2) of \cite{GMM} uses a level in the quotient avoiding the singular fibers of $q$. The passage to $X^\circ$ in this proof produces such levels.

\begin{lemma}\label{complement}
Over any $k$ as in \eqref{plane}, conditions \textup{(iv)} and \textup{(v)} of Theorem~\ref{C} are equivalent.
\end{lemma}
\begin{proof}
A derivation as in \textup{(iv)} extends to $A_f$ as above. Conversely let $\delta$ be a nonzero locally nilpotent $k$-derivation on $A_f$. Since $f$ is a unit there, $\delta(f)=0$. Choose $j\ge0$ clearing the denominators of $\delta(X),\delta(Y),\delta(T)$. The derivation $f^j\delta$ preserves $A$ and its $n$th power is $f^{jn}\delta^n$. Its restriction to $A$ is nonzero, since otherwise it would vanish on the localization as well.
\end{proof}

\Needspace{9\baselineskip}
\subsection{A family of automorphisms}
The following argument uses the pole method of Perepechko \cite[\S3]{pole}.

\begin{lemma}\label{family}
Over $\C$, if $G_S$ is uncountable, then $f$ is a coordinate.
\end{lemma}
\begin{proof}
For each positive integer $b$, take two triples of polynomials of degrees at most $b$, viewed as substitutions $q,q'$ on $A$. Impose
\[
 qq'=q'q=\mathrm{id},\qquad q(f)=a f,\qquad aa'=1 .
\]
The first equalities are tested on the three generators. Coefficient comparison defines a finite type affine scheme with the two additional scalar variables $a,a'$. Every element of $G_S$ preserves the principal ideal $(f)$ and thus sends $f$ to a unique nonzero scalar multiple of $f$. These schemes exhaust $G_S$. At one bound a coefficient $c$ of $q'$ takes infinitely many values, since $q'$ determines $q,a,a'$. Projection to the $c$-line is dominant. A closed point of its nonempty generic fiber gives an inverse pair over a finite extension of $\C(c)$. Take a pole of $c$ on the smooth projective curve of this field and a uniformizer $z$ there. Completion gives $q$ over $L=\C((z))$ with a pole in a coefficient of $q^{-1}$.

Let $\theta=z\,d/dz$ act on coefficients, and put $\nabla=q^{-1}\theta q$, $D=\nabla-\theta$. Both terms of the difference restrict to $\theta$ on $L$, so $D$ is an $L$-derivation. Also
\begin{equation}\label{log}
 D(f)=\frac{\theta(a)}{a}f,\qquad
 \frac{\theta(a)}{a}=\ord_z(a)+z\,\frac{u'}{u}\quad
 \text{if }a=z^{\ord_z(a)}u,\ u\in\C[[z]]^* .
\end{equation}

Suppose first that $D$ has maximal pole order $m>0$ on the generators. The coefficient $E=[z^{-m}]D$ on $A$ is a nonzero complex derivation, and $E(f)=0$ by \eqref{log}. For every $P\in A$,
\[
 [z^{-mn}]\nabla^n P=E^n P,\qquad
 \nabla^n P=q^{-1}\theta^n(q(P)).
\]
Indeed the lowest possible exponent decreases by $m$ at each step, and only $z^{-m}E$ contributes at that exponent, since $\theta$ preserves each Laurent degree. On the right, write $q(P)=\sum_\alpha a_\alpha x^\alpha$ with finite support. The orders of $\theta^n a_\alpha$ are bounded below by $\ord_z a_\alpha$. The polynomials $q^{-1}x^\alpha$ are fixed. Thus a common lower bound independent of $n$ holds for the right side. This proves local nilpotence of $E$, and Lemma~\ref{ga} applies.

Suppose next that $D$ is regular. Let $E=[z^0]D$. By the choice of $c$, some $q^{-1}x_i$ has leading term $z^{-j}v$ with $j>0$. Comparison of the leading possible terms in
\[
 (\theta+D)(q^{-1}x_i)=0
\]
gives $Ev=jv\ne0$. For $P\in A$, taking constant terms gives
\[
 E^n P=[z^0]q^{-1}\theta^n(q(P))
         =\sum_{j\in I} j^n b_j\qquad(n\ge0),
\]
where $0^0=1$, $I$ is a finite set of integers and $b_j\in A$. In fact $b_j=\sum_\alpha [z^j]a_\alpha\,[z^{-j}]q^{-1}x^\alpha$ in the preceding notation. Both series have lower bounds on their exponents, giving finiteness. Thus $\prod_{j\in I}(E-j)P=0$. Polynomial interpolation at the distinct integers in $I$ decomposes $P$ into eigenvectors. The eigenspaces form a $\Z$-grading by the derivation rule. Multiplication of weight-$j$ elements by $\lambda^j$ defines an algebraic $\Gm$-action, since the generators have finite weight decompositions. It is nontrivial and preserves $S$ by \eqref{log}.

The Koras--Russell linearization theorem for $\Gm$ on $\A^3_\C$ \cite[Theorem~4.1]{linear} puts this action in linear coordinates. Its image is an effective one-dimensional torus. Russell's Main Theorem \cite{Russell} applies to a linear torus of rank at least $n-2$ preserving a closed copy of $\A^{n-1}$ in $\A^n$, here $n=3$. It gives a coordinate defining $S$, necessarily a constant multiple of $f$.
\end{proof}

\section{An extension of the quadratic map and the boundary}\label{boundary}
Continue over $\C$ and let $h$ extend $J$. Fix $a\in\C^*$ with $h^*f=af$. For $K=\C(t)$ and $\Omega=\overline K$ put
\[
 R=A\otimes_{\C[f]}K=K[X,Y,T]/(f-t),\qquad
 Y'=\Spec(R\otimes_K\Omega).
\]
Here $f$ maps to $t$ and $A\to R$ is a localization. The surface $Y'$ is smooth by generic smoothness. It is integral. Indeed, if $f-\lambda=pq$ for $\lambda\in\C^*$ and $p,q$ nonconstant, the image of $p$ modulo $f$ is a unit, hence a constant. This gives $p\in\C+fA$, contradicting $0<\deg p<\deg f$. For $\lambda=0$ use \eqref{plane}. If $f-t$ factored over $\Omega$, the coefficients of the two factors would belong to a finite extension of $K$. On its base curve avoid their poles and the zeros of a chosen positive-degree coefficient of each factor. Specialization at any remaining closed point would give a factorization just excluded.

A completion will mean a smooth projective surface containing the given surface as a dense open subset. For a simple normal crossing boundary the dual graph has a vertex for each irreducible component and an edge for each intersection point. We record the genus and self-intersection at every vertex. Multiple edges are retained.

\begin{prop}\label{growth}
The surface $Y'$ has a completion whose boundary is a chain of smooth rational curves with an end component of self-intersection zero and an adjacent component.
\end{prop}

\subsection{A common specialization}
Choose a completion of $Y'$ with simple normal crossing boundary by resolving a projective closure at infinity. Mark its components and all their intersection points. The pair, the markings and the isomorphism of the open part with the hypersurface are defined over a finite extension of $\C(t)$. Choose a finitely generated $\Z[1/2]$-subalgebra $B_0$ of $\C$ containing the coefficients of $f,h,h^{-1},a,a^{-1}$, the parametrization of $S$, and polynomial lifts $b,c$ of $r,s$. Include the identities for these mutually inverse maps by adjoining the coefficients of the quotients in all the divisibilities by $f$. In particular we include the identities $h^*f=af$, $h^*b-c\in(f)$ and $h^*c-(c^2-b)\in(f)$, so that the restriction of the reduction is again $J$ in the reduced chart. Include also the constants needed to define the finite extension and the marked pair.

More explicitly, take the monic polynomial of a primitive element and write the finitely many coefficients of the data in its power basis. Invert denominators and the discriminant. This gives a finite \'etale surjective cover of $\Spec B_0[t,1/b_0(t)]$ for some nonzero $b_0\in B_0[t]$. We can localize further so that the projective surface and the marked boundary curves are smooth with geometrically integral fibers, the pair has relative simple normal crossings, and all intersections are the prescribed disjoint sections. Indeed these conditions hold over the generic point by construction. Spread out the isomorphism on the open part together with its inverse. By generic flatness we can make the projective family and each marked component flat over the cover. Now use openness of smoothness and geometric integrality for the proper flat families, and remove any extra intersections by properness. The image of the omitted closed set under the finite map is closed and misses the generic point. Shrinking the base to a principal open inside its complement retains a finite surjective cover. The genera and the degrees of the component normal bundles are constant in these families. Enlarge $b_0$ to account for these localizations and invert one nonzero coefficient of $b_0$ in $B_0$.

A closed point of $\Spec B_0$ has finite residue field of odd characteristic. In fact any field that is finitely generated as a ring is finite. In characteristic zero it would be a number field $L$ by Zariski's lemma, and all ring generators would belong to $\mathcal O_L[1/d]$ for one positive integer $d$, where $\mathcal O_L$ is its ring of integers. This is impossible since $1/p$ lies outside that ring for a prime $p\nmid d$, as $\mathcal O_L\cap\Q=\Z$. In positive characteristic apply Zariski's lemma over the prime field. Here $2$ is invertible. Let $\kappa$ be its algebraic closure. Over $\overline{\kappa(t)}$ the cover still has a point, as $b_0(t)$ remains nonzero. We obtain a smooth integral surface $\bar f=t$ with a completion having the same marked weighted graph as our completion of $Y'$. Bars denote reduction. The scalar $\bar a$ has finite order $m_0$. Hence $g=\bar h^{m_0}$ preserves $\bar f$ and acts on this geometric generic surface.

\subsection{Growth on a line}
For each $i\ge0$, the second component $p_i(z)$ of $J^i(0,z)$ satisfies
\[
 p_0=z,\qquad p_1=z^2,\qquad p_{i+1}=p_i^2-p_{i-1}\quad(i\ge1).
\]
Induction shows that $p_i$ is monic of degree $2^i$ in every characteristic. For each $n\ge1$ choose $\alpha_n\in\kappa$ outside the critical values of $p_{m_0n}$. This is possible since $2^{m_0n}$ is prime to the characteristic, so $p'_{m_0n}$ is nonzero. The choice is made separately for each $n$.

Over $\kappa$ the equations
\begin{equation}\label{simple}
 \bar f=0,\qquad \bar b=0,\qquad \bar c\circ g^n=\alpha_n
\end{equation}
have $2^{m_0n}$ simple solutions. On the smooth plane $\bar f=0$ the second equation is $r=0$, and the last becomes $p_{m_0n}(s)=\alpha_n$ there. Thus the last two differentials are independent on its tangent space, and the ambient Jacobian of all three equations is invertible. Replacing $0$ in the first equation by $t$, lift each solution to $\kappa[[t]]$. At every successive order the correction is uniquely obtained by solving the linear system with this same invertible Jacobian. The determinant stays a unit. The resulting points over $\kappa((t))$ belong to the \'etale locus of the three equations over $\kappa(t)$. This locus has dimension zero and is of finite type, so their coordinates are algebraic over $\kappa(t)$. Their joint finite extension embeds in $\overline{\kappa(t)}$. Distinct reductions ensure distinct generic points.

Let $Z$ be a completion over $\overline{\kappa(t)}$ resolving the projective closure in $\PP^3$, and let $H$ be the pullback of the hyperplane class. Choose $d\ge\max(\deg b,\deg c)$ and a very ample class $M$ on $Z$. The class $L=dH+M$ is very ample because $H$ is generated by its sections. Let $\Gamma_n\subset Z\times Z$ be the closed graph of the rational map induced by $g^n$, with projections $\pi_1,\pi_2$. In the Segre embedding for $L$ on both factors,
\begin{equation}\label{graph}
 \deg\Gamma_n=(\pi_1^*L+\pi_2^*L)^2
       =2L^2+2L\cdot(g^n)^*L .
\end{equation}
Both projections are birational, and the mixed term computes the graph pullback by the projection formula, or equivalently on a resolution of the graph.

To count the lifted points, homogenize $\bar b$ on the source and $\bar c-\alpha_n$ on the target to degree $d$. Multiply each pullback by a section of $M$ on its factor and a section of $L$ on the other, choosing all auxiliary sections nonvanishing at the finitely many points. These choices exist over an infinite field by avoiding finitely many proper linear subspaces. The two resulting hyperplanes cut the graph transversely at the lifted points. Any curve in the first hyperplane section contained in the second contributes no isolated point. For every other component the degree bounds the number of intersections with the second hyperplane. Summing, with multiplicities, gives
\[
 2^{m_0n}\le 2L^2+2L\cdot(g^n)^*L .
\]
Thus the first dynamical degree $\lambda_1(g)=\lim_{n\to\infty}(L\cdot(g^n)^*L)^{1/n}$ is at least $2^{m_0}$, using the limit formula in \cite[(1)]{Abb}.

By Abboud \cite[\S3.1, Proposition~3.1]{Abb}, a smooth affine surface over an algebraically closed field admitting an automorphism of first dynamical degree greater than one has a completion by a rational chain or a rational cycle. We use the standard form of the chain described there, with a zero-weight end and a neighbor. In the cycle case resolve nodes as necessary to obtain a simple normal crossing divisor of rational curves with first graph Betti number one.

\subsection{Transferring the graph}
Two smooth projective completions with simple normal crossing boundaries of the same smooth surface admit a common resolution by point blowups at infinity. Indeed, resolve the graph of their birational identification, which is an isomorphism on the open surface, and factor the two resulting birational morphisms of smooth surfaces into point blowups \cite[Tag 0C5Q]{Stacks}. A blowup at a smooth point of the boundary adds a rational leaf of weight $-1$ and reduces the old vertex weight by one. At a node it subdivides the corresponding edge by a rational vertex of weight $-1$ and reduces both adjacent weights by one.

Apply this to the marked reduction and the completion provided by the classification. Starting with the completion over $\Omega$, perform the same finite succession of graph operations. For a new leaf choose any smooth point away from the nodes, and for a subdivision choose the specified intersection. At an inverse step the curve to contract is smooth rational of square $-1$. It meets either a single neighbor transversely once or two distinct neighbors transversely once each at distinct points. Castelnuovo contraction \cite[Tag 0C2N]{Stacks} gives a smooth projective surface. In the second case the distinct points correspond to distinct tangent directions at the contracted point. The new boundary therefore has simple normal crossings and exactly the prescribed graph. These operations leave the open surface unchanged. Only the marked graph and the list of operations have been used.

\subsection{Integral monodromy}\label{monodromy}
We exclude the cycle over $\Omega$. Choose a smooth projective completion over $K$ with geometric simple normal crossing boundary, using resolution in characteristic zero. On passing to $\Omega$ the genera of the nonrational components and the first Betti number of the graph are independent of the completion, by the point modifications just described. In the cycle case all components are rational and the graph has first Betti number one.

Spread this pair over a nonempty open set $U=\C^*\setminus\{\beta_1,\ldots,\beta_q\}$ with open part $f^{-1}(U)$. Shrinking $U$ makes the family smooth proper with relative normal crossing boundary. The pair is differentiably locally trivial. For instance, locally lift base vector fields in relative normal crossing charts tangentially to every boundary stratum, patch by a partition of unity, and integrate on the proper family. Markings can be made on a finite cover. All monodromy below is taken on $U$ itself.

Fix a fiber $F=\bar F\setminus D$ with this compactification. The normalization sequence for $D$ computes $H^1(D,\Z)$ as the first cohomology of its dual graph, since each component is a projective line. Explicitly one takes the cokernel of the map from integer functions on the vertices to integer functions on the edges given by endpoint differences, choosing one orientation per edge. Thus $H^1(D,\Z)\simeq\Z$. The map
\[
 H^1(\bar F,\C)\longrightarrow H^1(D,\C)
\]
vanishes. On the smooth projective surface each class is represented by a sum of a holomorphic one-form and a conjugate holomorphic one-form. Both pull back to zero on each rational component. Periods on loops made of paths on those components vanish, and such loops generate the homology of $D$. The exact sequence of the pair gives a monodromy-equivariant injection
\[
 H^1(D,\Q)\hookrightarrow H^2(\bar F,D\,;\Q)=H^2_c(F,\Q).
\]
In particular monodromy about $0$ has eigenvalue $1$ or $-1$ on $H^2_c(F,\Q)$, since it acts on a rank-one integral group on the left. The orientation is preserved, so Poincar\'e duality gives the same eigenvalue on $H^2(F,\Q)$.

Put $M_2=H^2(F,\Z)$, a finitely generated group. Take free generators of $\pi_1(U)$ represented by based meridians of $0,\beta_1,\ldots,\beta_q$, and denote the monodromies by $T_0,\ldots,T_q$. Let $\mathcal H^2$ be the local system with fiber $M_2$. Since $U$ retracts to a bouquet of circles, its cellular cochain complex and the two-column cohomology spectral sequence of the fibration give
\begin{equation}\label{mono}
 H^1(U,\mathcal H^2)=
 \frac{M_2^{\,q+1}}{\{((T_i-1)v)_{0\le i\le q}\mid v\in M_2\}}
 \lhook\joinrel\longrightarrow H^3(f^{-1}(U),\Z).
\end{equation}
The arrow is the filtration inclusion of the $(1,2)$ term. No differentials enter or leave it, and the next filtration term is zero.

For $b'\in M_2$ consider the image of $(b',0,\ldots,0)$. Over a small punctured disk about $\beta_i$, $i>0$, the restricted degree-one class is the image of its $i$th component in $M_2/(T_i-1)M_2$, hence zero. Naturality in \eqref{mono} gives zero also in degree three on the inverse image of that punctured disk. Choose disjoint disks about all the $\beta_i$ avoiding $0$. Mayer--Vietoris glues our class with the zero classes over the inverse images of the full disks to a class on $X^\circ$. By the cohomological form of \eqref{thom} for $X^\circ=\A^3\setminus S$ we have $H^3(X^\circ,\Z)=0$. Thus the class in \eqref{mono} vanishes. This argument also works for $q=0$, when $f^{-1}(U)=X^\circ$.

It follows that $T_0-1$ is onto $M_2$. On the free quotient its determinant is $\pm1$. The characteristic polynomial of $T_0$ on this quotient therefore takes the value $\pm1$ at $1$. An eigenvalue $1$ gives value zero, and an eigenvalue $-1$ gives an even value by divisibility by $z+1$ in $\Z[z]$. This contradiction excludes the cycle and proves Proposition~\ref{growth}.

\Needspace{10\baselineskip}
\section{Descent on the generic surface}\label{descent}
We prove \textup{(iii)}$\Rightarrow$\textup{(i)} of Theorem~\ref{C} over $\C$. Put
\[
 R'=R\otimes_K\Omega=\Omega[Y'],\qquad \Delta=\Gal(\Omega/K).
\]
The group $\Delta$ acts on the second factor. Its fixed ring is $R$, as is seen by expressing elements of $R'$ in a $K$-basis of $R$.

\subsection{A pencil on the completion}
By Proposition~\ref{growth}, $Y'$ has a smooth projective completion $Z$ with boundary a chain of smooth rational curves. Let $C$ be the end component with $C^2=0$ and $E$ its neighbor. Thus $C\cdot E=1$.

The Albanese morphism of $Z$ maps the boundary to one point, since every morphism from $\PP^1$ to an abelian variety is constant and the chain is connected. If the Albanese image were a curve, a general fiber would contain a complete curve in the affine variety $Y'$. If it were a surface, the pullback $H$ of a very ample divisor on the Albanese variety would satisfy $H^2>0$ and $H\cdot C=0$. By the Hodge index theorem this would give $C^2<0$, since $C$ has positive intersection with an ample divisor on $Z$. Hence the Albanese morphism is constant. Its image generates the Albanese variety, whose dimension in characteristic zero is $h^1(Z,\mathcal O_Z)$. Thus $H^1(Z,\mathcal O_Z)=0$.

Since $\mathcal O_C(C)\simeq\mathcal O_{\PP^1}$, the sequence
\[
 0\longrightarrow\mathcal O_Z\longrightarrow\mathcal O_Z(C)
 \longrightarrow\mathcal O_C(C)\longrightarrow0
\]
gives two independent sections, one vanishing exactly along $C$ and another restricting to $1$ on $C$. They span $H^0(Z,\mathcal O_Z(C))$ and have no common zero. The resulting morphism $\pi:Z\to\PP^1$ has fiber $C$ over $\infty$ after a choice of base coordinate. Its restriction to $E$ has degree one, so $E$ is a section. In the Stein factorization the finite map to $\PP^1$ therefore has degree one, since its degree divides that of $\pi|_E$. A finite morphism of degree one onto the normal curve $\PP^1$ from an integral curve is an isomorphism. Thus $\pi$ has connected fibers. Its geometric generic fiber is smooth by generic smoothness and connected by Stein factorization. It has genus zero by adjunction, as its numerical class is that of $C$. The remaining boundary components are vertical, since they have zero intersection with $C$. Hence the generic fiber over $\Omega(z)$, with $z$ the affine base coordinate, is a smooth projective curve of genus zero with a rational point supplied by $E$. Removing the boundary deletes precisely that point.

Consequently $z$ is regular on $Y'$ and
\[
 R'\otimes_{\Omega[z]}\Omega(z)\simeq \Omega(z)[q]
\]
for an indeterminate $q$. Multiply $\partial/\partial q$ by a common nonzero denominator in $\Omega[z]$ for its values on a finite set of generators of $R'$. The resulting derivation preserves $R'$ and is locally nilpotent, since it kills the denominator. It is nonzero on $R'$ because its localization is nonzero.

\subsection{Conjugate derivations}
For a nonzero locally nilpotent $\Omega$-derivation $\delta$ of $R'$ write $B=\ker\delta$ and $F=\Frac B$. Choose $a_0\in R'$ and $j\ge1$ with $\delta^j a_0\ne0=\delta^{j+1}a_0$. For $b=\delta^{j-1}a_0$ we have $\delta b\ne0$ and $\delta^2b=0$. Then
\begin{equation}\label{slice6}
 (B\setminus\{0\})^{-1}R'=F[q],\qquad
 q=b/(\delta b),\qquad \delta q=1 .
\end{equation}
Indeed the localized kernel is $F$. If $\delta^{j+1}v=0$ and $j>0$, subtracting $(\delta^jv)q^j/j!$ from $v$ gives an element killed by $\delta^j$. Induction proves generation. Applying $\delta^j$ to a relation of degree $j$ proves algebraic independence. In particular $B$ has transcendence degree one over $\Omega$, and every element of $R'$ algebraic over $F$ belongs to $B$.

\begin{lemma}\label{tracedescent}
If $\ker\delta$ is stable under $\Delta$, then $f$ is a coordinate.
\end{lemma}
\begin{proof}
The conjugates $\gamma\delta\gamma^{-1}$, $\gamma\in\Delta$, have common kernel $B$. On the localization \eqref{slice6} they are locally nilpotent $F$-derivations. Each is of the form $a(q)\partial/\partial q$ with $a(q)\in F[q]$. If $\deg a\ge1$, the image of every nonconstant polynomial of degree $j$ has degree $j-1+\deg a\ge1$. Local nilpotence therefore forces $a\in F$. The conjugates commute on $F[q]$ and hence on $R'$.

Choose a finite Galois extension $L/K$ in $\Omega$ containing all coefficients needed to express $\delta(x_i)$ in a $K$-basis of $R$ for $1\le i\le3$. Then $\delta$ preserves $R\otimes_K L$ and each conjugate there depends only on the restriction of $\gamma$ to $L$. Choose a nonzero coefficient $\beta\in L$ of one of the $\delta(x_i)$. The derivation
\[
 D=\sum_{\gamma\in\Gal(L/K)}
       \gamma(\beta^{-1}\delta)\gamma^{-1}
\]
is invariant, and the coefficient in the chosen position of $D(x_i)$ equals $[L:K]$. The summands are commuting locally nilpotent derivations. For each element, every monomial in the multinomial expansion of a sufficiently high power of the sum contains a power of some summand killing the element. Thus $D$ restricts to a nonzero locally nilpotent $K$-derivation of $R$.

Now $R$ is the localization of $A$ at $\C[f]\setminus\{0\}$. Clearing the denominators of $D(x_i)$ by a common factor in this set gives a nonzero locally nilpotent derivation on $A$ killing $f$. The assertion follows from Lemma~\ref{ga}.
\end{proof}

If all nonzero locally nilpotent $\Omega$-derivations of $R'$ have the same kernel, Lemma~\ref{tracedescent} applies. Suppose two have distinct kernels. Their intersection is $\Omega$. Indeed, if a common element $b$ were nonconstant, each kernel would consist exactly of the elements of $R'$ algebraic over $\Omega(b)$, by \eqref{slice6} and transcendence degree one. Thus the Makar-Limanov invariant, the intersection of the kernels of all locally nilpotent $\Omega$-derivations, is $\Omega$.

The smooth affine surface $Y'$ is a hypersurface, hence a complete intersection. By Daigle and Kolhatkar \cite[Theorem~9.8]{DK}, it admits a presentation
\begin{equation}\label{dan6}
 R'=\Omega[u,v,w]/(uv-p(w))
\end{equation}
with $p$ nonconstant. Here and below we use $u,v,w$ also for their residue classes. The polynomial $p$ is squarefree, since a multiple root $\lambda$ would give a singular point $(0,0,\lambda)$. If $\deg p=1$, the equation eliminates $w$ and $Y'\simeq\A^2_\Omega$. The isomorphism and its inverse are defined over a finite extension of $K$. On the normalization of $\A^1_\C$ in that extension, delete the finitely many poles of their coefficients and of the coefficients witnessing the inverse identities modulo the defining equations. At every remaining closed point we obtain a complex plane fiber. The normalization is finite and surjective over $\A^1_\C$, so infinitely many distinct values of $t$ occur. By Proposition~\ref{fibers}, $f$ is a coordinate.

\subsection{The tree of subspaces}
Assume $\deg p\ge2$. In $R'$ put
\[
 V=\Span_\Omega\{1,u,v,w\},\qquad \ell=\Omega u,\qquad
 \mathcal G=\Aut_\Omega(R').
\]
Let $\mathcal A$ and $\mathcal B$ be the stabilizers in $\mathcal G$ of $V$ and $\ell$, respectively. Since $1,u,v,w$ are linearly independent, an element preserving $V$ is an invertible affine substitution on $u,v,w$ preserving the surface, and conversely.

We determine $\mathcal B$. If $g(u)=\alpha u$, $\alpha\in\Omega^*$, then $g$ extends to $R'[1/u]=\Omega[u,u^{-1},w]$ and preserves its subring $\Omega[u,u^{-1}]$. Comparing degrees in $w$ for $g$ and $g^{-1}$ shows that
\[
 g(w)=c u^i w+b(u),\qquad c\in\Omega^*,\quad i\in\Z,\quad
 b\in\Omega[u,u^{-1}].
\]
If the smallest exponent of $u$ on the right were $-j<0$, multiplication by $u^j$ followed by reduction modulo $u$ would give a nonzero polynomial of degree at most one in $w$ vanishing in $\Omega[v,w]/(p(w))$. This is impossible. Applying the same argument to $g^{-1}$ gives $i=0$, since its coefficient of $w$ has exponent $-i$. Thus $b=e+ur(u)$ with $e\in\Omega$ and $r\in\Omega[u]$. Reduction of $\alpha u g(v)=p(g(w))$ modulo $u$ gives $p(cw+e)=\alpha\beta p(w)$ for some $\beta\in\Omega^*$ by equality of degrees. It follows that
\[
 g(v)=\beta v+\frac{p(cw+e+ur(u))-p(cw+e)}{\alpha u}.
\]
Conversely these substitutions preserve $\ell$ and are invertible, by solving first for $u$, then $w$, then $v$.

These are the two factors in the amalgamated product theorem of Blanc, Bot and Poloni \cite[Theorem~3.6]{BBP}, using inverse pullback to identify the geometric group with the group of ring automorphisms. Hence
\[
 \mathcal G=\mathcal A*_{\mathcal A\cap\mathcal B}\mathcal B .
\]
The vertices of its tree are the subspaces $gV$ and $g\ell$, with one edge $(gV,g\ell)$ for each distinct such pair. Indeed the vertices are the left cosets of the factors and the edges are the left cosets of their intersection. The graph is connected since the factors generate $\mathcal G$. A closed path without backtracking would yield an alternating product of elements of the two factors outside their intersection lying in the intersection, contrary to the normal form for an amalgamated product.

Every ring automorphism $\tau$ of $R'$ inducing a field automorphism $\sigma$ of $\Omega$ acts on this tree by images of subspaces. To see this, let $\sigma p$ denote the polynomial obtained by applying $\sigma$ to the coefficients of $p$. The elements $\tau(u),\tau(v),\tau(w)$ give a presentation with polynomial $\sigma p$. By \cite[Theorem~3.2]{BBP} there are $c,\lambda\in\Omega^*$ and $e\in\Omega$ with
\[
 (\sigma p)(cw+e)=\lambda p(w).
\]
The identity gives $\lambda uv-(\sigma p)(cw+e)=\lambda(uv-p(w))$. Thus the map $C_\sigma$ acting by $\sigma$ on coefficients and sending $(u,v,w)$ to $(u,\lambda v,cw+e)$ is a semilinear automorphism fixing $V$ and $\ell$ setwise. It follows that $\tau C_\sigma^{-1}$ and $\tau g\tau^{-1}$ are both in $\mathcal G$. The image of the edge $(gV,g\ell)$ is the edge indexed by $(\tau g\tau^{-1})(\tau C_\sigma^{-1})$. Applying this to $\tau^{-1}$ proves the assertion. The action respects both vertex types.

\subsection{The fixed vertices}
The orbit of $V$ under $\Delta$ is finite, since $u,v,w$ are defined over a finite extension of $K$. The union of the paths joining vertices of this orbit is a finite invariant tree. Successive removal of leaves gives an invariant vertex or edge. In the latter case the endpoints are separately fixed since their types differ.

If a vertex $g\ell$ is fixed by $\Delta$, use $g(u),g(v),g(w)$ as the generators in \eqref{dan6}. In these generators $\Omega u$ is invariant. The formulas
\[
 \delta(u)=0,\qquad \delta(w)=u,\qquad \delta(v)=p'(w)
\]
define a derivation since $\delta(uv-p(w))=0$. On inverting $u$ it is $u\,\partial/\partial w$, so it is locally nilpotent and its kernel there is $\Omega[u,u^{-1}]$. The intersection of this ring with $R'$ is $\Omega[u]$, since clearing a negative lowest exponent and reducing modulo $u$ would annihilate a nonzero constant. Hence $\ker\delta=\Omega[u]$ is $\Delta$-stable, and Lemma~\ref{tracedescent} applies.

Otherwise there is a unique fixed vertex $V_0$ of type $gV$. Indeed the path between any two distinct such fixed vertices would be fixed pointwise and contain a vertex of type $g\ell$. Since $h^*f=af$, the automorphism $h^*$ of $A$ extends to $R$ and acts on $K$ by $t\mapsto at$. Extend this field automorphism to an automorphism $\sigma$ of $\Omega$. Then
\[
 H(b\otimes\lambda)=h^*(b)\otimes\sigma(\lambda),
 \qquad b\in R,\quad \lambda\in\Omega ,
\]
is well defined on $R'$ and normalizes $\Delta$, since $H\gamma H^{-1}$ acts on the second factor by $\sigma\gamma\sigma^{-1}$ and fixes the first. Thus $HV_0=V_0$ by uniqueness.

The space $V_0$ contains $1$ and generates $R'$ as an $\Omega$-algebra. Choose $d$ such that all three $x_i$ belong to the span of products of at most $d$ members of $V_0$. This finite-dimensional $\Omega$-space is preserved by $H$. Hence it contains $(h^n)^*x_i$ for every $n\ge0$ and every $i$.

Fix a monomial order in $x_1,x_2,x_3$. Division by $f-t$ gives unique representatives in $\Omega[x_1,x_2,x_3]$ supported on monomials indivisible by its leading monomial, since every nonzero multiple has leading monomial divisible by it. The representative map is $\Omega$-linear, so the representatives of the preceding finite-dimensional space have support in a fixed finite set, obtained by taking the union of the supports for a basis. For each $(h^n)^*x_i$ the division can be performed over $\C[t]$, since the leading coefficient of $f-t$ is in $\C^*$. Specializing the division identity at $t=0$ therefore gives representatives modulo $f$ of uniformly bounded degree. In detail, let $M$ bound these degrees. Write $\iota:\A^2_\C\to S$ for the chosen parametrization and $\rho:\A^3_\C\to\A^2_\C$ for polynomial lifts of its inverse coordinates $r,s$. Since $\rho h^n\iota=J^n$, substitution of the three representatives gives
\[
 \deg J^n\le(\deg\rho)\,M\,(\deg\iota).
\]
This contradicts the degree $2^n$ of the second component of $J^n(0,s)$. The fixed vertex of type $g\ell$ must therefore exist. This proves that $f$ is a coordinate.
\section{Proofs of the extension equivalences}\label{proofAC}

\begin{proof}[Proof of Theorem~\ref{C}]
If $A=k[f,u,v]$, every automorphism of $S$ is given in the induced coordinates $u,v$ by a pair of polynomials with polynomial inverse. Use the same pair on $A$ and fix $f$. This proves \textup{(i)}$\Rightarrow$\textup{(ii)}. Applying \textup{(ii)} to $J$ gives \textup{(iii)}. Also $\partial/\partial u$ in this coordinate system gives \textup{(iv)}. Lemma~\ref{complement} proves \textup{(iv)}$\Leftrightarrow$\textup{(v)}. For an uncountable $k$ the distinct translations give \textup{(ii)}$\Rightarrow$\textup{(vii)}$\Rightarrow$\textup{(vi)}.

Over $\C$, the implications back to \textup{(i)} from \textup{(iii)}, \textup{(iv)} and \textup{(vi)} follow, respectively, from Sections~\ref{boundary}--\ref{descent} and Lemmas~\ref{ga} and~\ref{family}. We detail the field reduction for these three implications.

For \textup{(iii)} choose a subfield $k_0$ finitely generated over $\Q$ containing the coefficients of $f$, the chosen chart, its inverse, the extension and its inverse. Include the coefficients in the identities modulo $f$ as in the proof of Theorem~\ref{moving}. In case \textup{(iv)} include instead the coefficients of the three images of the generators under the derivation along with the data of the plane. Nonvanishing and local nilpotence persist under base change. Indeed a nonzero coefficient remains nonzero, and it suffices to check that some power kills each generator. For a product this follows from the iterated Leibniz rule, since each summand of high enough order differentiates at least one factor past its bound. Embed $k_0$ in $\C$. The complex result makes $f$ a coordinate there. Proposition~\ref{fibers} descends this to $k_0$, and extension of scalars to $k$ gives \textup{(i)}.

In case \textup{(vi)} take $k_0$ containing the plane data alone. Since $G_S$ is uncountable, one of the inverse-pair schemes of Lemma~\ref{family}, defined over $k_0$, has infinitely many $k$-points. A zero-dimensional finite type algebra over a field is finite-dimensional, hence has only finitely many geometric points. The scheme therefore has positive dimension, which is preserved after extending along an embedding $k_0\hookrightarrow\C$. A positive-dimensional complex affine variety has uncountably many points, by Noether normalization on a positive-dimensional component. These points give distinct automorphisms, since the inverse and multiplier are unique. Apply Lemma~\ref{family} and descend as above.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{A}]
The equivalence of \textup{(i)} and \textup{(iv)} is Theorem~\ref{C} applied to every image. The implications \textup{(i)}$\Rightarrow$\textup{(ii)}$\Rightarrow$\textup{(iii)} are immediate from the classes of equations. For the converse, take an arbitrary $f$ in \eqref{plane} of total degree $d$. Its degree-$d$ homogeneous part is nonzero at some vector in $k^3$, since $k$ is infinite. Make this vector the $Y$-direction by completing it to a basis. Multiplying $f$ by a nonzero scalar makes the coefficient of $Y^d$ equal to one. Now perform the triangular substitution
\[
 X\longmapsto X,\qquad Y\longmapsto Y+XT^N,\qquad T\longmapsto T .
\]
Its inverse uses $Y-XT^N$. The monomial $Y^d$ contributes the leading term $X^dT^{Nd}$. Every other monomial $X^iY^jT^\ell$ has $j<d$ and $\ell\le d-j$, hence contributes only powers of $T$ of degree at most
\[
 Nj+\ell\le Nd-(N-1)(d-j)<Nd.
\]
This proves \textup{(iii)}$\Rightarrow$\textup{(i)}, since the changes preserve the quotient up to isomorphism and preserve the property of being a coordinate.
\end{proof}

\begin{corollary}\label{swap}
Over $\C$, $\AS(\C)$ is equivalent to the following assertion. For every parametrized closed embedding $\iota\colon\A^2\hookrightarrow\A^3$, the interchange of its two parameters extends to an ambient involution.
\end{corollary}
\begin{proof}
For a coordinate plane use the extension fixing the first coordinate $f$ as in Theorem~\ref{C}. Conversely, fix $\iota$ and precompose it by $(r,s)\mapsto(r+b,s)$ for each $b\in\C$. The swaps in the resulting charts act in the original chart as $(r,s)\mapsto(s+b,r-b)$. Their restrictions are distinct and their extensions all preserve the same image. Apply Theorem~\ref{C}\textup{(vi)}.
\end{proof}

\clearpage
\section{Translation in a Weyl algebra}\label{shift}
We return to an arbitrary field $k$ of characteristic zero. A polynomial $g$ in $n$ variables and a polynomial $h$ in the same variables are \emph{stably equivalent} over $k$ if $g\circ L=h$ for some polynomial automorphism $L$ in $l\ge n$ variables, with both polynomials viewed in the larger ring. Shpilrain and Yu \cite[Proposition~1.1(c)]{SY} treated stable coordinates in three variables over $\C$. For a translation it suffices to start with one plane fiber.

\begin{lemma}\label{stabilize}
Assume \eqref{plane}. If $f$ and $f+1$ are stably equivalent over $k$, then $f$ is a coordinate.
\end{lemma}
\begin{proof}
Write $S_b=\Spec(A/(f-b))$. The identity $f\circ L=f+1$ implies $f\circ L^n=f+n$. Its inverse gives $f\circ L^{-n}=f-n$. Restriction gives inverse isomorphisms between $S_0\times\A^{l-3}$ and $S_n\times\A^{l-3}$ for every positive integer $n$. Hence for $A_n=A/(f-n)$ we have
\[
 A_n[z_1,\ldots,z_{l-3}]\simeq_k k^{[l-1]} .
\]
The inclusion of $A_n$ has a left inverse given by evaluation at $z_i=0$. This makes $A_n$ a retract of a polynomial ring, and it has transcendence degree two by the displayed identity. By Chakraborty, Dasgupta, Dutta and Gupta \cite[Theorem~5.8]{retract}, every such retract over a field of characteristic zero is a polynomial ring in two variables. The positive integers give infinitely many distinct elements of $k$. Proposition~\ref{fibers} completes the proof.
\end{proof}

\subsection{The center in positive characteristic}
We prove a statement for a pair of arbitrary polynomials. The use of a bound independent of the characteristic follows the argument of \cite[\S6.2, Lemma~3]{BKK}.

\begin{prop}\label{transfer}
Let $g,h\in k[x_1,\ldots,x_n]$. If an automorphism $\Phi$ of $\Mat_e(W_N(k))$ over $k$, with $N\ge n$, carries $gI_e$ to $hI_e$, then $g,h$ are stably equivalent over $\bar k$ in $2N$ variables. Conversely, stable equivalence over $k$ gives such an automorphism over $k$ for some $N$ and every $e\ge1$.
\end{prop}
\begin{proof}
For any commutative coefficient ring $B$ the ordered monomials
\[
 x^\alpha\partial^\beta
 =x_1^{\alpha_1}\cdots x_N^{\alpha_N}
   \partial_1^{\beta_1}\cdots\partial_N^{\beta_N}
 \quad(\alpha,\beta\in\Z_{\ge0}^N)
\]
form a basis of the algebra defined by the Weyl relations. Commuting the derivatives past the variables proves spanning by induction on word length and the number of inverted pairs. For independence, act on $B[X_1,\ldots,X_N,Z_1,\ldots,Z_N]$ by multiplication by $X_i$ and by $\partial/\partial X_i+Z_i$, respectively. The relations hold, and application to $1$ sends the displayed monomials to $X^\alpha Z^\beta$. This argument also works in positive characteristic.

Let $B\subset k$ be a finitely generated $\Z$-subalgebra containing the coefficients of $g,h$ and of the images under $\Phi,\Phi^{-1}$ of the matrix units and of $x_iI_e,\partial_iI_e$. These elements generate the matrix algebra. The ordered basis shows that the relations, both inverse identities and $\Phi(gI_e)=hI_e$ hold over $B$. The Bernstein degree of a matrix is the maximum of $|\alpha|+|\beta|$ over all nonzero terms in its entries, where $|\alpha|=\sum_i\alpha_i$. Assign degree $-\infty$ to the zero matrix. Commutation introduces only terms of smaller degree. Hence degrees of products are at most the sums of the two degrees. Fix a bound $D$ for the images of all generators under both maps.

Reduce at a maximal ideal of $B$. Its residue field $\kappa$ is finite, of characteristic $p>0$. We still have an inverse pair. The center of the reduced matrix algebra is
\[
 \kappa[x_1^p,\ldots,x_N^p,\partial_1^p,\ldots,\partial_N^p]I_e .
\]
Indeed commutation with the matrix units forces a scalar matrix with one common Weyl entry. The commutators $[\partial_i,x^\alpha\partial^\beta]$ and $[x_i,x^\alpha\partial^\beta]$ are, respectively,
\[
 \alpha_i x^{\alpha-\mathbf e_i}\partial^\beta,\qquad
 -\beta_i x^\alpha\partial^{\beta-\mathbf e_i},
\]
where $\mathbf e_i$ is the $i$th unit vector and a term with zero coefficient is omitted. Distinct contributing monomials stay distinct, so every exponent in a central entry is divisible by $p$. The basis also proves algebraic independence of the displayed generators of the center.

The inverse pair restricts to an inverse pair on the center. Each central generator is the $p$th power of a generator of Bernstein degree one. Its image has Bernstein degree at most $pD$ and thus ordinary degree at most $D$ in the central variables. This holds for the inverse too. Let $\bar g,\bar h$ denote reduction of the two polynomials. Since $x_i$ commute with one another, raising the given identity to the $p$th power yields the relation
\[
 \bar g^{(p)}\circ L_p=\bar h^{(p)}
\]
in the $2N$ central variables, where $(p)$ raises coefficients to the $p$th power and $L_p$ is the tuple of images of these variables. Applying inverse Frobenius to the coefficients of both tuples yields polynomial inverses of degrees at most $D$ carrying $\bar g$ to $\bar h$ by substitution.

Introduce indeterminates for the coefficients of two tuples $L,M$ of $2N$ polynomials of degree at most $D$. Let $C$ be the quotient of this polynomial algebra over $B$ by the coefficients of the identities
\[
 L\circ M=M\circ L=\mathrm{id},\qquad g\circ L=h .
\]
For each maximal ideal of $B$ we have obtained a solution over its residue field. For any nonzero $b\in B$, a maximal ideal of $B[1/b]$ has a finite residue field, since this is a finite type $\Z$-algebra. Its contraction to $B$ is maximal, as the image of $B$ is a finite domain, and avoids $b$. Thus $B\to C$ is injective. In particular $C\otimes_B\Frac B$ is nonzero and remains nonzero after extending to $\bar k$. The Nullstellensatz gives the asserted inverse pair over $\bar k$.

Conversely a polynomial substitution automorphism $\psi$ in $N$ variables acts on differential operators by $P\mapsto\psi P\psi^{-1}$. It sends multiplication by $g$ to multiplication by $\psi(g)$ and sends each derivative to a derivation, a polynomial combination of the partial derivatives by its values on the variables. In characteristic zero this realizes an automorphism of $W_N(k)$. For clarity, the usual action on polynomials is faithful. If $\sum_\beta b_\beta(x)\partial^\beta$ acts as zero, evaluation on $1$ gives $b_0=0$, and evaluation on $x^\beta$ inductively in order $|\beta|$ gives $\beta!\,b_\beta=0$, where $\beta!=\prod_i\beta_i!$. Applying conjugation entrywise proves the converse.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{D}]
For \textup{(i)}$\Rightarrow$\textup{(iv)} choose $A=k[f,u,v]$. The derivative $P=\partial/\partial f$ holding $u,v$ fixed belongs to $W_3(k)$ by the change of coordinates in Proposition~\ref{transfer}. In those coordinates $P$ commutes with all three partial derivatives, so $\ad P$ differentiates only the coefficients of an ordered differential operator. This gives local nilpotence and $[P,f]=1$.

For \textup{(iv)}$\Rightarrow$\textup{(ii)} the exponential of $\ad P$ is finite on each element. The iterated Leibniz rule proves multiplicativity, and the exponential with the opposite sign gives the inverse. Since the second commutator with $f$ is zero, the image of $f$ is $f+1$. Extending by the identity on the other Weyl pairs, which commute with the first three, and then applying the map entrywise gives \textup{(iii)} for all $N,e$. Conversely, \textup{(iii)} implies stable equivalence of $f$ and $f+1$ over $\bar k$ by Proposition~\ref{transfer}. Lemma~\ref{stabilize} over $\bar k$ and descent in Proposition~\ref{fibers} give \textup{(i)} over $k$.

For \textup{(i)}$\Rightarrow$\textup{(vi)} take the polynomial automorphism $F$ of $\A^3_k$ translating the first coordinate by one in the chart $(f,u,v)$. Thus $f(F(x))=f(x)+1$. Use the doubling construction of Meng \cite[proof of Proposition~1.4]{Meng}. With column vectors $x,y$ and Jacobian matrix $JF=(\partial F_i/\partial x_j)$ put
\[
 B(x,y)=y^{\mathsf t}F(x),\qquad
 \nabla B=(JF(x)^{\mathsf t}y,F(x)).
\]
Writing $G=F^{-1}$, the inverse at $(u',v')$ is $(G(v'),JG(v')^{\mathsf t}u')$, since $JF(G(v'))JG(v')=I_3$. Finally, exchanging the two output triples in \textup{(vi)} gives \textup{(v)} for $l=6$. Lemma~\ref{stabilize} proves \textup{(v)}$\Rightarrow$\textup{(i)}.
\end{proof}

\begin{corollary}
Assume \eqref{plane} over $\C$ and put $g(x,y)=f(x+\mathrm i y)$, where $\mathrm i^2=-1$. Then $f$ is a coordinate if and only if some polynomial gradient automorphism $\nabla B$ of $\A^6_\C$ satisfies $g\circ\nabla B=g+1$.
\end{corollary}
\begin{proof}
In the linear coordinates $u=x+\mathrm i y$, $v=(x-\mathrm i y)/2$, take $B=v^{\mathsf t}F(u)$ with $F$ as above. Differentiation gives
\[
 B_x=JF(u)^{\mathsf t}v+\tfrac12 F(u),\qquad
 B_y=\mathrm i JF(u)^{\mathsf t}v-\tfrac{\mathrm i}2F(u).
\]
Hence the output in the same linear coordinates is $(F(u),JF(u)^{\mathsf t}v)$, an automorphism by the preceding inverse formula. Conversely conjugating any gradient automorphism as stated by this linear change gives a translation of $f(u)$ in six variables. Apply Theorem~\ref{D}\textup{(v)}.
\end{proof}

\end{document}